\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={One Rational Orbit Approximates a Kummer K3 Surface at Almost Every Prime at Once},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newtheorem*{theorem*}{Theorem}
\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}

\title[Simultaneous approximation on a Kummer K3 surface]{One Rational Orbit Approximates a Kummer K3 Surface at Almost Every Prime at Once}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25322842}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/ZJKLT.ACBVC}{mathpreprints.org/ZJKLT.ACBVC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let \(E\) be the elliptic curve \(y^2=x^3-x\) and let \(X\) be the minimal resolution of \((E\times E)/\{\pm1\}\) over \(\mathbb Q\). We construct a finitely generated group of rational automorphisms of \(X\) and a set \(S\) of primes omitting \(O(B^{1-\delta})\) primes up to \(B\), for some \(\delta>0\), such that every orbit in \(\prod_{p\in S}X(\mathbb Q_p)\) is dense. Equivalently, the group acts transitively modulo every integer supported on \(S\), including arbitrary prime powers. On every finite product of the prime reductions its image contains the product of the alternating groups.

In particular a single rational orbit gives simultaneous approximation on a density-one set of places. This proves a quantitative density-one form of the approximation predicted by Skorobogatov for this surface. Konstantinou, Navone and Spencer obtained density of rational points separately at every prime for this example. Logan and Patashnick obtained alternating actions subject to transitivity. We prove transitivity by combining a torsion obstruction at \(3\), Bourgain's incidence bound for fractional linear transformations and a genus-five family of covers controlling the passage between twist classes. Intersecting rational curves then separate the primes and lift the action to all depths.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_strong-approximation-kummer-k3-orbits/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:48 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25322842}{doi:10.5281/zenodo.25322842} (latest \href{https://doi.org/10.5281/zenodo.25322841}{25322841}) $\cdot$ \href{https://github.com/david44hello/paper_strong-approximation-kummer-k3-orbits/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04117}{Hexagon 2612.04117}
\item \textbf{2026-12-23, 15:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25569222}{doi:10.5281/zenodo.25569222} $\cdot$ \href{https://github.com/david44hello/paper_strong-approximation-kummer-k3-orbits/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_strong-approximation-kummer-k3-orbits/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 21 of 32 checked statements are proved unconditionally (the rational involution formulas away from vanishing denominators, SL2 reduction surjectivity, and two-torsion Klein group in~Section~2, lattice counting in~Section~3, collision, matrix-family, branch-value, and platonic-order calculations in~Sections~4 and~5, square and quadratic-character identities of~Section~6, basis, standard-pair, and simultaneous-transitivity lemmas of~Sections~7 and~8, and finite-coordinate label-table, separation, commutator, error-propagation, three-cycle, and product-alternating steps of~Section~9), and 11 (the long-entry orbit-transitivity, normal-kernel grid, digit-shifting, disk-fibre transitivity, finite-reduction density, suborbit-bound, line-primitivity, small-support, small-support alternating, and alternating-group action steps and the global assembly theorem of~Sections~7.1--9) are proved from unformalized geometric inputs established for this surface in~Sections~7.1--9 of this paper (long-entry orbit reachability, kernel-grid invariance, transversality and digit shifts, properness and smoothness of local reductions, exceptional-line actions, crossing curves, line-elimination data, and local transitivity, residue-disk, primitivity, suborbit-size, and small-support hypotheses), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The full main strong-approximation and weak-approximation theorems, Kummer K3 surfaces, rational curves, Frobenius primes, and the geometric verification of the local inputs are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Statements and scope}

\begin{itemize}
\tightlist
\item
  A single rational point and a fixed finite list of automorphisms suffice for arbitrary simultaneous local approximation on a set of primes of density one.
\item
  On the same set, arbitrary even permutations of the points of finitely many prime reductions can be prescribed independently by a single word in the generators.
\end{itemize}

\begin{theorem*}
Let \(X=\operatorname{Kum}(E^2)\) be as in the abstract. There exist a smooth proper model \(\mathcal X\) away from finitely many primes, a finitely generated subgroup \(\Gamma\le\operatorname{Aut}_{\mathbb Q}(X)\) acting on that model, a constant \(\delta>0\) and a set \(S\) of primes of this model with
\[
\#\{p\le B\mid p\notin S\}=O(B^{1-\delta})
\]
such that the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every positive integer \(n\) supported on \(S\), \(\Gamma\) acts transitively on \(\mathcal X(\mathbb Z/n\mathbb Z)\).
\item
  For every finite \(T\subset S\), the image of \(\Gamma\) in the product of the permutation groups on \(\mathcal X(\mathbb F_p)\) for \(p\in T\) contains the product of their alternating groups.
\end{enumerate}
\end{theorem*}

In particular the action on the product of the \(p\)-adic points over \(S\) is minimal, meaning every orbit is dense. A rational starting point can be taken at the crossing of two rational curves. We do not claim that the omitted primes are finite or determine the full adelic closure.

\subsection*{Context}

Skorobogatov \cite[{p. 1859}]{S} conjectured that the Brauer--Manin obstruction accounts for weak approximation on K3 surfaces over number fields. Because \(\operatorname{Br}(X)/\operatorname{Br}_0(X)\) is finite, the Brauer--Manin set is open in the adelic points, so our density of \(X(\mathbb Q)\) in \(\prod_{p\in S}X(\mathbb Q_p)\) establishes, on a set \(S\) of density one, the projection to \(\prod_{p\in S}X(\mathbb Q_p)\) of the density predicted by \cite{S} (without asserting weak approximation modulo Brauer--Manin at the real place or at omitted primes). For the very curve used here Konstantinou, Navone and Spencer \cite[{Theorem 1.4}]{KNS} prove density of rational points at each prime taken separately. For non-CM elliptic curves \(E/\mathbb Q\) with \(E(\mathbb Q)[2]=\{O\}\) \cite[{Theorem 1.3}]{KNS} they prove simultaneous density over a suitably chosen infinite set of primes. Their method of generating local groups on twists, including their use of covers of curves, motivates part of our argument. An obstacle for simultaneous generation is that different finite groups can have many common prime factors.

Logan and Patashnick \cite[{Theorem 4 and Proposition 6}]{LP} study alternating quotients for squares of elliptic curves with full rational two-torsion, proving for their group \(A_0\) both individual alternating actions and a product of alternating groups conditional on transitivity on each factor. Their use of the projective action on exceptional curves and of elliptic fibrations is particularly relevant to \S{}\S{}8--9. Our argument proves transitivity first and gives independent proofs of the permutation and lifting assertions for our own group. Neither manuscript is needed as a proof input.

\subsection*{Strategy}

A coordinate involution has three uses. In characteristic zero its values at two translates can be made too close at three to be distinct torsion coordinates. Reducing this obstruction rules out small orders with few exceptional primes. At intermediate orders the same formula gives many incidences for a family of projective transformations. At large orders the two projections of the involution give a third elliptic map on a biquadratic curve, linking the two possible twists. These arguments use the two-torsion and the count of primes with a large second invariant factor. Finally we use automorphisms of the surface to pass from one prime to many. The largest selected prime can be isolated along a configuration of rational curves, even over residue rings.

\section{Geometry and generators}

Shift the coordinate by one, so that \(E=E_1\) in the notation below. Write \(f(X)=X(X-1)(X-2)\). Let \(E_d\) denote \(d v^2=f(x)\), with origin at infinity. Write \(B_0=\{0,1,2,\infty\}\) for both the branch labels and the corresponding two-torsion points, specifying group sums by the group law when needed. We use the Kummer model obtained by blowing up the sixteen two-torsion points of \(E^2\) and then quotienting by simultaneous negation \cite[{Chapter 1, Example 1.3(iii)}]{H}. Its sixteen disjoint exceptional curves \(D_{ij}\) are projective lines of tangent directions. The grid consists of these curves with the eight strict transforms of the images of \(E\times\{j\}\) and \(\{i\}\times E\), called horizontal and vertical curves. The grid is connected by rational transverse crossings. Indeed at a two-torsion pair take odd parameters \(u,v\) on the factors. On one blowup chart the quotient parameters are \(u^2,v/u\), giving the stated incidences and transversality.

Take the following rational automorphisms.

\textbf{Linear maps and translations.} Integral determinant-one matrices act on the two factors by the group law, and translations by \(E[2]^2\) commute with simultaneous negation. These actions lift to the resolution. The linear action on tangent lines is the usual projective action, using invariant differentials to identify tangent spaces.

\textbf{The coordinate involution.} Write \(x,y\) for the two first coordinates and \(z\) for the product of ordinates, so \(z^2=f(x)f(y)\). Put \(L=x+y-3\), \(D=3xy-2x-2y\). Use the map
\[
r=2xL/D,\qquad t=2yL/D,\qquad
z'=4L(2x-y)(2y-x)z/D^3 .
\]
Indeed \(r-1=(x-2)(2x-y)/D\) and \(r-2=2(x-1)(x-2y)/D\), with symmetric identities for \(t\). The map on the base is a nontrivial involution on a generic line \(y=kx\) by its trace-zero fractional linear matrix. The lift also squares to the identity. In fact, writing \(u=2L/D\) and \(A=(2x-y)(2y-x)\), the successive scales on the base are \(u,1/u\), while \(D(r,t)=-2uA/D\) and \(A(r,t)=u^2A\). Thus the successive factors on \(z\), starting with \(2uA/D^2\), multiply to one. Denote this involution by \(\gamma\).

\textbf{The pencil.} We also require an automorphism interchanging the roles of an exceptional and a horizontal curve. Choose distinct nonzero \(a,b\in E[2]\), writing \(O\) for the origin. Use the strict transforms of the images of \(P=O\), \(Q=O\) and \(P-Q=a\), together with \(D_{OO},D_{Oa},D_{aO}\). The three group curves meet pairwise at these three nodes before resolution and have distinct tangent directions there. Thus we obtain a reduced cycle of six smooth rational curves of square \(-2\) each by adjunction. Their sum is nef of square zero. The curves \(D_{Ob}\) and \(Q=a\) (strict transform) meet this cycle once each, respectively on \(P=O\) and \(D_{Oa}\). By \cite[{Proposition 2.3.10}]{H} over \(\overline{\mathbb Q}\) the sum defines an elliptic pencil. Indeed the intersection one excludes any multiple, and the two curves are sections. All data descend to \(\mathbb Q\), since the complete linear system is defined there and the sections are rational. Translation on the generic fiber taking the first section to the second gives the required automorphism, denoted by \(\beta\).

Here a birational self-map of a smooth projective K3 surface in characteristic zero is regular. On a common resolution, each birational morphism to \(X\) factors as a finite composition of point blowups; hence the two pulled-back nowhere vanishing two-forms are proportional, since blowing up a point preserves the space of regular two-forms, and their zero sets are exactly the exceptional loci of the respective morphisms by the blowup formula. Hence the same curves are contracted on both sides and the maps descend in both directions by normality.

Denote by \(\Gamma\) the group generated above. It is finitely generated since the integral linear group is generated by elementary shears. All statements about reduction omit finitely many primes so that the model is smooth proper, all generators and inverses act on it, and all displayed geometric incidences persist. Such an omission suffices by spreading out this finite data. For an odd prime the points off the exceptional lines are pairs \((P,Q)\) in one of the two groups
\[
G_d=E_d(\mathbb F_p),\qquad d\in\mathbb F_p^\times/\mathbb F_p^{\times2},
\]
taken up to simultaneous negation and excluding two-torsion pairs. Indeed Frobenius fixes or negates any lift, giving the two twists. The image in the double cover has \(z=d v_Pv_Q\). The grid includes every pair with a two-torsion entry. We use \(X(\mathbb F_p)\) also for the points of this smooth model.

We will repeatedly use surjectivity of \(\mathrm{SL}_2(\mathbb Z)\to\mathrm{SL}_2(\mathbb Z/n)\) for every \(n\). Over each local factor elementary row additions reduce any unimodular column to the first standard vector (first make its upper entry a unit, then the lower entry one, then the upper one, then the lower zero). A final addition removes the upper right entry. Lift the elementary operations independently by the Chinese remainder theorem.

\section{The two group structures}

For each twist write
\[
G_d\simeq\mathbb Z/N_d\oplus\mathbb Z/m_d,\qquad m_d\mid N_d .
\]
Here \(m_d\) is even by the rational two-torsion. For large \(p\), Hasse's bound \cite[{IV.9.4}]{M} gives \(|G_d|\asymp p\) and \(|G_d|<2p\). The rational two-torsion gives \(4\mid |G_d|\), excluding \(|G_d|=p\). Hence \(p\nmid |G_d|\) and the asserted two-generator description follows from the structure of geometric torsion \cite[{II.6.3}]{M}. In fact every prime factor of \(|G_d|\) is strictly smaller than \(p\).

For any fixed \(0<\eta<1/100\), the primes up to \(B\) for which \(m_d>p^\eta\) for at least one of the two twists number \(O_\eta(B^{1-\eta})\). To see this, Frobenius \(F\) fixes \(E_d[m_d]\) pointwise, so its trace is \(2\) modulo \(m_d\) by the Tate module description \cite[{II.6.3--5}]{M}. For \(p\equiv3\bmod 4\), the involution \(x\mapsto2-x\) pairs the character values with their negatives and gives trace zero, whence \(m_d\mid 2\).

For \(p\equiv1\bmod4\), the automorphism \(\iota:(x,v)\mapsto(2-x,iv)\) with \(i^2=-1\) is rational over the prime field. Its square is negation. Frobenius commutes with \(\iota\), so lies in \(\mathbb Q(\iota)\) in the rational endomorphism algebra. Indeed by \cite[{II.6.7}]{M} this centralizer has dimension at most two by embedding after scalar extension into the centralizer of a nonscalar two-by-two matrix on the rational Tate module, say at three. The order \(\mathbb Z[\iota]\) is the full ring of integers of \(\mathbb Q(\iota)\). The integral characteristic polynomial and determinant formula \cite[{II.6.4--5, IV.9.1}]{M} now give
\[
F=a+b\iota,\qquad a,b\in\mathbb Z,\qquad a^2+b^2=p .
\]
In particular \(m_d\mid 2(a-1)\) and \(m_d\mid 2b\), by taking traces of \(F-1\) and \(\iota(F-1)\) (and for the quadratic twist, whose Frobenius is \(-F\), the same reasoning gives \(m_d\mid 2(a+1)\) and \(m_d\mid 2b\)). On a dyadic interval \((Y,2Y]\) put \(j=m_d/2\). If \(m_d>p^\eta\), count the pairs \((a,b)\) in a square of side \(O(\sqrt Y)\) congruent to \((\pm 1,0)\) modulo \(j\). For each \(j\) there are \(O(Y/j^2+\sqrt Y/j+1)\) such pairs, and summing over \(Y^\eta/2<j\ll\sqrt Y\) gives \(O(Y^{1-\eta}+\sqrt Y\log Y)=O(Y^{1-\eta})\), as desired.

\section{Small orbits and torsion at three}

Call a \(\Gamma\)-orbit on \(X(\mathbb F_p)\) disjoint from the grid an outside orbit. For such an orbit let \(h\) be the largest order of a coordinate point, taken over both entries of all its pairs in the two twists. Orders can equally be taken in \(E(\overline{\mathbb F}_p)\). We show that the primes up to \(B\) admitting an outside orbit with \(h\le p^{1/30}\) number \(O(B^{3/10})\).

\textbf{Separation.} Normalize a valuation above three on \(\overline{\mathbb Q}\) by \(v(3)=1\). Distinct finite integral first coordinates of torsion points of \(E\) cannot agree modulo \(3\) (meaning valuation of the difference at least one). To see this, \(E\) has good reduction at three and trace zero there by counting its four points. Thus multiplication by three in the special fiber is minus the square of Frobenius by \cite[{II.6 and IV.9}]{M}. In a formal parameter at the origin its series over \(\mathbb Z_3\) has linear term \(3z\) and coefficients through degree eight divisible by three. At any \(v(z)>1/8\) the linear term strictly dominates the others. Iterating multiplication by three can never give zero there, and multiplication by a unit preserves the valuation. Hence a nonzero formal torsion point has parameter valuation at most \(1/8\).

If the common reduced first coordinate is not a branch value, choose signs so the points reduce together. Their first-coordinate difference has valuation that of the formal parameter of their difference, by \'etaleness. At a branch value translate the center by the corresponding two-torsion point. Use an odd local parameter \(z\) there, for instance the ordinate. The first coordinate is an integral series in \(z^2\) with unit linear coefficient in \(z^2\), so the valuation of the difference is the sum of those for \(z_1-z_2\) and \(z_1+z_2\). These are the parameter valuations of the difference and sum by the formal group law, since each series is the indicated linear factor times a unit. Both are nonzero points when the first coordinates differ. This proves separation.

\textbf{A collision forced by the involution.} Start over \(\overline{\mathbb Q}\) with torsion points \(P,Q\) such that no primitive integral combination belongs to \(E[2]\). We allow swapping the pair with one sign reversed or adding one entry to the other, and independent translations by two-torsion. We can achieve one integral first coordinate \(x\) and two distinct integral choices \(y_1,y_2\) for the other by translation, with \(x+y_j\) units at three. Indeed, the orbit of a reduced point under the four translations gives at least three finite first coordinates unless that point has order four. A reduced two-torsion point gives the three finite coordinates \(0,1,2\), and a reduced point outside \(E[4]\) gives four. This follows since opposite points in a translate orbit can coincide in projection only when twice the point is two-torsion. If at least one entry is not of reduced order four, put it second. If both have reduced order four, replace one by their sum if their doubles agree. Otherwise their two sets of reduced first coordinates have size two. The three possible sets for the three different nonzero doubles are pairwise disjoint. If necessary use the sum, with the third double, as second entry. At most one of the second sets is the negative of the first set. Choose another and then choose \(x\) whose negative does not occur.

In the formula for \(r\) the denominator is now a unit and
\[
r(x,y_j)+x=\frac{3x(xy_j-2)}{3xy_j-2(x+y_j)}\equiv 0\pmod{3}.
\]
The two values are different since the fractional linear determinant is \(-6f(x)\ne0\). By separation at least one is not the first coordinate of any torsion point. This argument does not require that the input orders be prime to three.

\textbf{Counting the exceptional primes.} For an outside orbit as above and large \(p\), choose a pair and lift it to torsion points in characteristic zero of the same orders by good reduction on prime-to-\(p\) torsion \cite[{II.4.2--4.3, II.6.3}]{M}: at good reduction the kernel of \([m]\) is finite \'etale over \(\mathbb Z_p\) for \(p\nmid m\), so reduction bijects geometric \(m\)-torsion with its special fiber while preserving the group law and orders. A primitive combination landing in two-torsion would reduce to a point of the grid after completing the row to an integral determinant-one matrix, impossible. Apply the preceding construction. The transformed torsion inputs still have orders at most \(h\). Indeed their orders divide twice the least common multiple of the original orders, prime to \(p\), and reduction preserves these orders. The transformed reductions remain in the given orbit. A vanishing denominator in the reduced formula for \(r\) would give the point at infinity in that coordinate, again on the grid, since the determinant is nonzero there. Thus one has a triple of finite torsion coordinates \(x,y,z\) of orders at most \(h\) satisfying
\[
0\ne 2x(x+y-3)-z(3xy-2x-2y)\equiv0\pmod{\mathfrak p}
\]
at a place above \(p\). Here \(z\) lifts the reduced first coordinate of the image under the involution, using the input choice giving a nontorsion value in characteristic zero.

For completeness the absolute logarithmic heights of all torsion first coordinates are bounded by a constant. The duplication function is a fixed morphism of degree four on the projective line, so its value at \(x\) has height \(4h_{\mathrm{abs}}(x)+O(1)\). The estimate follows by the triangle inequality for homogeneous forms and the reverse inequality by expressing powers of the two variables in the ideal of those forms, with unit bounds at almost all places. Apply at an element of maximal height in the finite forward orbit under duplication. The nonzero algebraic number on the left above therefore also has bounded height. For each Galois orbit of triples the product formula bounds the sum of \(\log p\) over possible rational primes by a constant times the field degree of a representative, which is the orbit size. With \(Z=B^{1/30}\) there are \(O(Z^3)\) coordinates of order at most \(Z\) by summing the sizes of the torsion groups \cite[{II.6.3}]{M}. Summing over all triples gives \(O(Z^9)\) as asserted.

\section{From intermediate orders to long orders}

Write \(\alpha=1/30\). We specify a sufficiently small absolute \(\eta>0\) below. At any sufficiently large prime with \(m_d\le p^\eta\) in both twists, an outside orbit with \(h>p^\alpha\) must contain an entry of order at least \(p^{9/10}\), which we call a long entry.

\textbf{The matrix family.} For fixed \(x\) the first output coordinate is \(r=M_x(y)\) for
\[
M_x=\begin{pmatrix}2x&2x(x-3)\\3x-2&-2x\end{pmatrix},\qquad \det M_x=-6 f(x).
\]
Distinct nonbranch parameters give distinct projectivities, by the ratio of the first-row entries. We record why on any single twist these matrices satisfy the nonconcentration needed for \cite[{Proposition 1}]{B}. Since \(f(x)\) has fixed square class \(d\) for nonbranch points in that twist, the determinants have constant square class. If the determinants are nonsquares, first multiply all matrices on the left by one fixed nonsquare-determinant matrix \(J\) (otherwise \(J=I\)). Rescale individually to determinant one. Any coset of a proper subgroup of \(\mathrm{SL}_2(\mathbb F_p)\) contains at most an absolute constant of the resulting matrices.

Here are details of the group assertion. A proper subgroup has proper projective image, since the central kernel has order two and \(\mathrm{SL}_2(\mathbb F_p)\) is perfect for \(p>3\) (conjugate elementary unipotents by diagonal matrices to exhibit them as commutators). If the subgroup has order divisible by \(p\), its projective image fixes a point. Otherwise two distinct fixed points of Sylow \(p\) groups would give both full opposite unipotent groups, which generate. For projective order \(n>1\) prime to \(p\), count incidences of nonidentity elements with their two fixed points over the algebraic closure. If exceptional point orbits have stabilizer orders \(a_i>1\), then
\[
\sum_i(1-1/a_i)=2-2/n .
\]
Two summands imply fixed points, and three sorted summands have orders \(2,2,a\) or \(2,3,a\) with \(a\le5\) in the latter case. The former gives an orbit of size two and the latter \(n\le60\). These exhaust the possibilities. Consequently each coset of a subgroup of projective order greater than \(60\) sends some fixed argument to one of at most two specified points. For every fixed \(y\) in the geometric projective line, \(x\mapsto M_x(y)\) is nonconstant of degree at most two, by the quadratic numerator for finite \(y\) and the formula \(2x/(3x-2)\) at infinity. For \(y=2/3\) the denominator is constant. Otherwise for finite \(y\) cancellation requires \(2y/(3y-2)\) equal to \(0\) or \(3-y\), hence \(y=0,1,2\) and the reduced map has degree one. This proves the assertion.

\textbf{Incidences.} Suppose \(p^\alpha<h<p^{9/10}\). Let \(A_0\) consist of the first coordinates of points of order at most \(h\) in either twist. Such an order divides \(N_d\), and for \(j\mid N_d\) the number killed by \(j\) is at most \(jm_d\). Hence
\[
|A_0|\le h\sum_d m_d\tau(N_d)\le h p^{\eta+o(1)}
\]
for the two square classes, where \(\tau\) is the divisor count. Choose an orbit pair with first point \(P\) of order \(h\). For each unit \(a\) modulo \(h\) lift it to a unit \(a'\) modulo \(N_d\) by the Chinese remainder theorem, then lift \(\operatorname{diag}(a',1/a')\) at level \(N_d\) by \S{}2. Applying these diagonal actions gives at least \(\varphi(h)/2\) different first coordinates in a single twist. For each such first point the shear gives at least \(h/2\) different second coordinates. All the resulting pairs have both coordinates in \(A_0\) and their first output coordinates also lie there. We have therefore found at least \((h/2-1)|S_0|\) incidences for the corresponding set \(S_0\) of normalized matrices acting from \(A\) to \(A\), where \(A\) is the finite part of \(A_0\cup J(A_0)\), losing at most one per matrix for a pole of \(J\).

Apply Bourgain's bound \cite[{Proposition 1}]{B} with \(\varepsilon=1/25\) and parameter \(r=2\), writing \(\rho>0\) for its saving, decreased to at most \(1/2\). Fix
\[
\eta=\alpha\rho/4=\rho/120.
\]
We have \(|A|\geq |A_0|\geq \varphi(h)/2\gg p^{\alpha/2}\), so \(1\ll |A|\). Also \(|A|<p^{1-\varepsilon}\) and \(|A|<|S_0|^2\), since \(\varphi(h)=h^{1-o(1)}\). For each coset of a proper subgroup its intersection with \(S_0\) has size at most \(60<|S_0|^{1-\varepsilon}\). These are exactly hypotheses (2)--(4) there, with the incidence equation for a matrix of rows \((a,b),(c,d)\) being \(cuv-au+dv-b=0\) at points \((u,v)\in A^2\). The number of incidences is at most \(|S_0||A|^{1-\rho}=o(h|S_0|)\), a contradiction. This proves the order assertion.

\section{Coupling two twist classes}

We give the distribution statement used for long cyclic subgroups. Fix source and target twists \(d,e\), and fix \(P\in G_d\) with first coordinate \(x\) outside a bounded exceptional set. Set
\[
V=\{(a_0,a_1,a_2)\in\mathbb F_2^3\mid \textstyle\sum a_i=0\}
\]
and let \(\sigma\) interchange the last two entries. Write \([u]\) for the square class of a nonzero field element, written additively in \(\mathbb F_2\). On \(E_d\) the classes of points modulo doubling are identified with \(V\) by
\[
\bar P=([d(x-i)])_{0\le i\le2}.
\]
Indeed, in monic coordinates \((dx,d^2v)\) these are the three differences from the roots, with square product. Their square roots generate the covering given by multiplication by two. To see this, the first two differences are independent modulo squares in the function field over the algebraic closure, since their divisors are doubles of divisors representing distinct nonzero two-torsion classes. They become squares under doubling by the tangent formula. For a monic cubic with roots \(a,b,c\), the difference at \(2P\) from \(a\) is the square of \(((X-a)^2-(a-b)(a-c))/(2Y)\) at \(P=(X,Y)\). Frobenius on the halves therefore gives the stated signs, with kernel \(2G_d\) on rational points. This defines the classes also at excluded coordinates. Both sides have order four.

For \(Q\) of coordinate \(y\) and target points \(R,T\) of coordinates \(r,t\) given by the involution, use the signs of their ordinates determined up to simultaneous inversion by the image of \((P,Q)\). Away from zeroes and poles,
\[
rt=xy\left(\frac{2(x+y-3)}{3xy-2x-2y}\right)^2,\qquad
(r-1)(t-2)=-2(x-2)(y-1)\left(\frac{2x-y}{3xy-2x-2y}\right)^2.
\]
The third identity is obtained by interchanging \(x,y\). Thus
\[
\bar R+\sigma\bar T=\sigma\bar P+\bar Q+c,
\qquad c=(0,[-2],[-2]). \tag{A}
\]

\textbf{The biquadratic curve.} Adjoin to \(\mathbb F_p(y)\) the square roots of \(f(y)/d\) and \(f(r)/e\). The branch sets of the two double covers are disjoint. Indeed \(r\) is fractional linear in \(y\), taking \(0,1,2,\infty\) to
\[
3-x,\quad 2x,\quad x/2,\quad 2x/(3x-2).
\]
These avoid \(0,1,2,\infty\) whenever \(x\) avoids the eight values \(\{0,1/2,2/3,1,2,3,4,\infty\}\) (and we exclude only boundedly many further \(x\) if any affine degeneration occurs). The fiber product of the smooth double covers is smooth, since over every base point at least one cover is \'etale. The disjoint branch sets give independent square classes over \(\overline{\mathbb F}_p(y)\), so this projective curve \(C\) is geometrically integral. There are eight geometric branch points, each with two ramification points of index \(2\), hence \(2g(C)-2=-8+16=8\) by Riemann--Hurwitz. It carries the three maps \(Q,R,T\) to \(E_d,E_e,E_e\) of degrees \(2,2,4\), respectively. The ordinate at \(T\) is determined by the product formula for the involution and transforms by the product of the two sign characters. For \(x\notin\{0,2/3,1,2,\infty\}\), \S{}5 gives degree two for \(t\) in \(y\). Thus over the geometric constant field \(k\) we have \(\deg(T)=[k(C):k(t)]/[k(E_e):k(t)]=8/2=4\). All three maps extend by properness. We discard only boundedly many points where the affine formulas degenerate.

\begin{stmt}{Lemma 6.1}
Put \(G=G_d\times G_e\times G_e\). For any coset \(a+U_0\) of any subgroup of \(G\), the number of retained rational points of \(C\) giving a triple in this coset is
\[
p\,\frac{|(a+U_0)\cap L|}{|L|}+O(\sqrt p), \tag{B}
\]
where \(L\) is the affine coset in \(G\) specified by (A). The constant is absolute, including when the index of \(U_0\) grows.
\end{stmt}

\begin{proof}
On each elliptic factor use the finite \'etale isogeny \(F-1\) for \(p\)-power Frobenius \(F\), with constant kernel the rational group. Pull their product back to \(C\). In a geometric fiber the relative Frobenius displacement at a rational point is exactly the triple of values. Let \(J\subseteq G\) be the geometric monodromy subgroup, equivalently the stabilizer of one geometric component under translations. We show \(J=L-L\).

The quotient of a Lang cover by twice its kernel is the doubling cover. Indeed \(F-1=[2]\circ h\) for an isogeny \(h\) since \(F-1\) kills the full two-torsion. Then \(h\) kills \(2G_d\) on the corresponding factor, and its degree \(|G_d|/4\) equals the order of that subgroup. Moreover, for any \(g\in G_d\) and a half \(g'\) with \(2g'=g\) we have \((F-1)(g')=(h\circ[2])(g')=h(g)\) (equivalently, for a rational point \(A\) and a Lang lift \(Y\) with \((F-1)(Y)=A\), the half \(h(Y)\) of \(A\) has Frobenius difference \(F(h(Y))-h(Y)=h(A)\)). Thus the sign coordinates just described identify the quotient group \(G_d/2G_d\) with \(V\), agreeing with the Kummer-class Galois action on geometric monodromy. Consequently the two independent scalar equations in (A) hold homogeneously on \(J\), by the displayed square identities. Moreover the first two projections \(Q,R\) give all of \(V^2\) on reduction of \(J\) modulo two. Over the algebraic closure of the constants, the six functions \(y-i,r-i\) have independent square classes on the base line by disjoint branch sets. In the biquadratic field exactly the span of the two defining products becomes square, as follows by listing its three quadratic subextensions.

We next prove the inclusion
\[
2G_d\times 2G_e\times 4G_e\ \subseteq\ J.
\]
Work over the algebraic closure of the constants. Fix one of the three maps \(i\) of degree \(n_i\) and write \(\xi\) for the generic point of its target elliptic curve. Add the triples of values over the \(n_i\) points above \(\xi\). The sum is \(n_i\xi\) in position \(i\) and zero in both other positions. Indeed, on the biquadratic cover \(C/\mathbb P^1_y\), let \(\sigma_1\) negate the ordinate of \(Q\) while fixing that of \(R\), and let \(\sigma_2\) negate the ordinate of \(R\) while fixing that of \(Q\); then \(\sigma_2\) fixes \(Q\) and negates \((R,T)\), \(\sigma_1\) fixes \(R\) and negates \((Q,T)\), and \(\sigma_1\sigma_2\) fixes \(T\) and negates \((Q,R)\). In each case the stabilizing involution pairs the generic sheets above \(\xi\) and cancels the other two slots.

Choose a lift of each triple to the product Lang cover, always in one fixed geometric component of its pullback to \(C\) (stable under the Galois group over the algebraically closed constant field). Add those lifts in the product of elliptic curves. Every Galois displacement of the sum over the function field of \(\xi\) lies in \(J\). In fact a Galois element permutes the sheets, and over each sheet two lifts in that component differ by an element of \(J\). Another lift of the sum of triples is obtained by taking \(n_i\) times a Lang lift of \(\xi\) in position \(i\) and zero elsewhere. These two lifts differ by a constant in \(G\), so have identical displacements. The Lang cover on the individual elliptic curve is geometrically connected, hence the displacements of a lift of \(\xi\) exhaust its full kernel. This proves the inclusion for the three degrees \(2,2,4\).

Finally the mod-two image of \(J\) projects onto every class at \(T\) by (A) and independence at \(Q,R\). Doubling representatives and subtracting the first two coordinates by the inclusion just proved gives every element of \(2G_e\) modulo \(4G_e\) in the third slot alone. Hence \(2G\subseteq J\), proving \(J=L-L\).

There exists a retained rational point for large \(p\) by Weil's bound for smooth curves \cite[{\S{}IV, no. 21, Theorem 13, Corollary 3}]{W} (also recalled in \cite[{(1)}]{AP}), so all displacements lie in the same coset \(L\) of \(J\). Indeed Frobenius acts on the set of components by a fixed translation of \(G/J\), as it commutes with \(G\). One retained rational point identifies that translation by (A). Now pull back the Lang cover along the triple minus \(a\), and quotient the resulting curve by \(U_0\). Subtracting \(a\) changes the displacement by \(-a\) and leaves the geometric subgroup unchanged, since over the algebraic closure one can translate by a Lang lift of \(-a\). If the desired coset meets \(L\), each geometric component is then defined over \(\mathbb F_p\), of degree \(m=[J:J\cap U_0]\) over \(C\). On one such component a rational point below has either zero or \(m\) rational lifts, the latter precisely for displacements in \(a+U_0\). Indeed the component is a torsor over \(C\) under \(J/(J\cap U_0)\), and the displacement vanishes in \(G/U_0\) exactly in the specified coset. Its genus is \(1+4m\) by \'etaleness. Apply the same Weil bound and divide by \(m\). The discarded points affect this by \(O(1)\). This proves (B), including the empty case.
\end{proof}

\section{Connecting long orders}

In each twist fix coordinates \(G_d=\mathbb Z/N_d\oplus\mathbb Z/m_d\), \(m_d\mid N_d\). Suppose \(m_d\le p^\eta\) for both twists, where \(\eta<1/100\). Call a coordinate point long if its order is at least \(p^{9/10}\). We show that every pair with a long entry reaches a single orbit under the integral determinant-one transformations and the involution.

First rotate the long entry into the first position, with a sign as necessary, and arrange that its coordinate \(x\) avoids the finite exclusions in Lemma 6.1. Here and below, if \(P\) has order \(n\) one may keep the first point equal to \(aP\) for any unit \(a\) modulo \(n\) by using a matrix congruent to \(\operatorname{diag}(a',1/a')\) modulo the group exponent, lifting \(a\) to a unit \(a'\) at that exponent. This is possible by the Chinese remainder theorem and surjectivity of integral reduction. There are at least \(\varphi(n)/2\) resulting coordinates. For the resulting pair \((P,Q_0)\) we may vary \(Q\) over \(Q_0+\langle P\rangle\) by shears. Prescribing the class modulo doubling \(\bar Q\) of any one such choice cuts this down to a coset of index at most \(4|G_d|/n\) in \(G_d\).

Take as target the untwisted group \(G_1\) with invariants \(N,m\). For a fixed allowed \(\bar Q\), put \(b=\sigma\bar P+\bar Q+c\). Choose any classes \(\bar R,\bar T\) satisfying
\[
\bar R+\sigma\bar T=b .
\]
Lift these classes arbitrarily modulo \(mG_1\). We may simultaneously impose that the first component of \(R\) in \(\mathbb Z/N\) is prime to every \(\ell\mid N\) with \(\ell\nmid m\). In the uniform distribution on \(L\), \(Q\) is uniform in \(G_d\). Given an allowed \(Q\), each compatible pair of residues modulo \(mG_1\) has probability \(4/m^4\), as \(m\) is even and (A) has index four. Divisibility of the first component by primes outside \(m\) is independent of these choices by the Chinese remainder theorem. Inclusion--exclusion in (B) gives a main term at least
\[
\frac{pn}{4|G_d|m^4}\prod_{\ell\mid N,\ \ell\nmid m}(1-1/\ell)
\ \gg\ p^{9/10-4\eta-o(1)}
\]
and an error \(O(2^{\omega(N)}\sqrt p)=p^{1/2+o(1)}\), where \(\omega\) counts distinct primes. In particular these choices are realized by points of the orbit. The signs are compatible since the triple was counted on the curve of the preceding section.

In a first application choose \(\bar R\) corresponding to an odd first component in the fixed cyclic decomposition of \(G_1\), and take the uniquely determined \(\bar T\), and at every odd prime dividing \(m\) prescribe the first cyclic component of \(R\) to be one modulo its full power in \(m\). We then have \(R\) of order \(N\) and \(\bar R\ne0\). Repeat with this new long point in first position. It can again be moved off the finite exclusions by unit multiplication, which preserves its class modulo two. Varying the second point by the first now gives at least two choices for \(b\).

For all but one \(b\in V\) the equation \(\bar R+\sigma\bar T=b\) admits an ordered basis of \(V\) as solution. In fact \(\sigma\) fixes one nonzero vector \(w\) and interchanges the other two. Taking the latter two in order gives zero, and taking \(w\) first with either of the others gives both nonfixed vectors. Choose such a basis. In \(G_1/mG_1\) lift the basis to a pair with determinant one modulo \(m\). This is possible by elementary matrices at two and arbitrary determinant-one choices at the odd primes. Here the change from the sign coordinates on \(V\) to the cyclic coordinates modulo two is invertible, so its determinant is one over \(\mathbb F_2\). The realized pair therefore generates \(G_1\) with determinant one modulo \(m\), since at primes outside \(m\) the first component of \(R\) already generates.

All such pairs belong to one integral determinant-one orbit. With rows the coordinates of the two points, the first column is unimodular modulo \(N\). Lift the second column from modulo \(m\) to modulo \(N\), then add \(m\) times a vector to correct the determinant to one modulo \(N\), possible by unimodularity. The matrix lifts to \(\mathrm{SL}_2(\mathbb Z)\) by elementary elimination over each local factor and the Chinese remainder theorem. The pair is thus obtained from the two standard generators. This proves the assertion.

\subsection{Transitivity over prime fields}

Let \(S\) consist of all primes above a fixed threshold (excluding at least \(p\le 5\), the finitely many bad primes of the smooth proper model and of the finite generator and incidence data in \S{}2, and the finitely many primes below the asymptotic thresholds of \S{}\S{}3--7) satisfying the bound of \S{}3 on both \(m_d\) and excluding the small-order exceptions of \S{}4. We use \(\delta=\eta=\rho/120\) from \S{}5. The bounds of \S{}\S{}3--4 give the required exceptional count. Each exceptional line is transitive under its stabilizer, using integral matrices congruent to the identity modulo two with arbitrary reduction modulo \(p\). Every horizontal and vertical curve is an image of an exceptional line by \S{}2. The grid therefore belongs to one orbit, since its crossings are rational. This orbit contains a long entry by taking \((P,O)\) with \(P\) of order \(N_1=|G_1|/m_1\). Every outside orbit would also contain a long entry by \S{}\S{}4--5, contradicting the uniqueness just proved. Thus \(\Gamma\) is transitive modulo every \(p\in S\).

\section{Separating primes and lifting}

Fix a finite subset of \(S\) with assigned positive depths and let \(p\) be its largest prime. Let \(\Delta\) be the kernel in \(\Gamma\) of the actions at the specified powers of the smaller primes. With \(G_d(q)\) denoting a twist group at \(q\), set
\[
M=2\prod_{q<p}\left(q^{k_q}\prod_{d=+,-}|G_d(q)|\right) ,
\]
where the products run over the smaller selected primes and their two twists, with both twist orders included for each prime. Every factor is prime to \(p\) by \S{}3.

\subsection{Integral shears}

For \(M\mid n\) the shear \((P,Q)\mapsto(P,Q+nP)\) and the shear with the two roles reversed belong to \(\Delta\). Here are the details at a smaller prime \(q\). By smoothness we can test on integral lifts. Off the exceptional lines in reduction, a lift to the blown-up square (finite \'etale of degree two over the complement of the exceptional curves) exists over the unramified quadratic extension by \'etaleness. The first point reduces into one of the twist groups, and after multiplication by its group order reduces to the origin. In the formal group, multiplication by \(q\) takes parameters in \(q^j\) into \(q^{j+1}\) for \(j\ge1\), by the linear term. This proves the assertion there.

At a point reducing to an exceptional line use odd parameters centered at the appropriate two-torsion points by translation. The shear preserves these centers since \(n\) is even. Work on the chart \(w=u^2\), \(s=v/u\) of \S{}2 with \(w\in q\mathbb Z_q\), \(s\in\mathbb Z_q\). In the other chart interchange the roles of \(u,v\) as parameters. Write \(\mathcal F\) for the one-variable formal group law in the chosen parameter. In the first chart the transformed coordinates are
\[
w'=w,\qquad s'=\mathcal F(us,[n]u)/u.
\]
This is an integral series in \(w\) with polynomial coefficients in \(s\), by oddness under simultaneous negation. The quotient \([n]u/u\) is divisible by \(q^{k_q}\) on this chart. Indeed for an input \(uA\) with \(A\) integral, \([q](uA)/u\) is \(A\) times a series in \(wA^2\) with constant term \(q\). Iterate, starting with the part of \(n\) prime to \(q\). Therefore \(s'\equiv s\bmod q^{k_q}\). In the opposite chart write \(u=vs\) and \(w=v^2\). Then \(\mathcal F(v,[n](vs))/v\equiv1\bmod q^{k_q}\) by the same computation, so both the new square and the new ratio agree to the required depth. This also proves the assertions at \(w=0\).

At \(p\) take \(n\) additionally divisible by the two orders \(|G_d(p)|\). It is still free modulo \(p\). We obtain the subgroup \(U\) acting on the set of \(\mathbb F_p\)-points of the special fiber trivially off the exceptional lines and by the same \(\mathrm{PSL}_2(\mathbb F_p)\) on all sixteen lines. Indeed both elementary shears occur with arbitrary parameters, and these generate the group on directions.

\subsection{Transitivity of the kernel}

On the special fiber every exceptional line lies in a single \(\Delta\)-orbit by \(U\). Every horizontal or vertical curve also does, by conjugation using \(\beta\), translations and the linear group, since \(\Delta\) is normal. The grid is connected by rational crossings, hence lies in one orbit. Each generator sends some grid curve onto a grid curve. For the involution on coordinates this follows for instance at the label \((1,1)\), exchanged with \((2,2)\) by the regular base transformation and its inverse there. Hence the orbit of the grid is stable under \(\Gamma\) by normality. Transitivity in \S{}7 proves that \(\Delta\) is transitive modulo \(p\).

\subsection{Two tangent directions}

Fix a rational crossing \(z\) of an exceptional line and a horizontal curve. We prove transitivity throughout its residue disk modulo \(p^k\) for every \(k\). At each stage \(j\ge1\) we can translate the next digit along the exceptional tangent by any amount, uniformly over this disk, without changing the previous digits. In the chart \(w=u^2\), \(s=v/u\) the horizontal curve has \(s=0\). Choose an integer \(n\) divisible by \(M\) with \(n\equiv p^ja\bmod p^{j+1}\). Then
\[
w'=w,\qquad s'\equiv s+p^ja\pmod {p^{j+1}} .
\]
In fact \([p](Z)\equiv p Z\) through degree one, its cubic coefficient is divisible by \(p\) for \(p\ge5\) and the remaining nonlinear terms have degree at least five. The cubic assertion follows because in characteristic \(p\) the differential of multiplication by \(p\) vanishes identically, by translation. After division by \(uA\), terms of degree at least five contribute \(O(w^2)\) in \(p^2\mathbb Z_p\), even for unit coefficients. Thus \([p](uA)/(uA)\equiv p\bmod p^2\) for integral \(A\) as \(u^2\in p\mathbb Z_p\). Iteration gives \([n]u/u\equiv n\bmod p^{j+1}\), including when \(n/p^j\) is a multiple of \(p\). In \(\mathcal F(us,[n]u)/u\) all nonlinear terms contain both a factor \(w\) and the quotient \([n]u/u\). This proves the congruence.

At any other fixed rational direction one can first apply an integral determinant-one change of coordinates taking it to the horizontal direction. Conjugating the preceding shears by a fixed element \(g\) taking an exceptional line onto the horizontal curve through \(z\) now gives translations along its tangent at \(z\). Indeed the preimage of \(z\) on that exceptional line is rational, and for \(j\ge 1\) the Taylor expansion \(g(\eta+p^j\delta)\equiv g(\eta)+p^j\,dg_{\bar z}(\delta)\pmod{p^{j+1}}\) (as \(2j\ge j+1\)) shows that conjugation acts on the next digit by the invertible differential at the reduced point. Normality keeps these transformations in \(\Delta\). The two tangents span by transversality. Adjusting successively for \(1\le j<k\) therefore gives the disk assertion. Any two points modulo \(p^k\) can first be taken separately into this disk by transitivity modulo \(p\), and the transformation used for the target can then be inverted.

By induction, first match all smaller primes and then use \(\Delta\) at the largest. This proves simultaneous transitivity at every finite collection of depths. Properness identifies the local points with integral points and smoothness gives surjectivity of reduction at every depth. The corresponding residue cylinders form a basis for the product topology, proving the density assertion.

\section{Alternating quotients}

Fix a sufficiently large retained prime. Write \(\Omega=X(\mathbb F_p)\) and let \(K\) denote the permutation group obtained from the kernel of the actions at the specified smaller prime powers. Thus \(K\) is normal in the full image, is transitive and contains the subgroup \(U\) acting diagonally by \(\mathrm{PSL}_2(\mathbb F_p)\) on the sixteen exceptional lines and trivially off their union \(\mathcal D\). Use the same tangent coordinates on all these lines by translation.

\textbf{Separating the lines.} Label them by \(E[2]^2\). The four source lines which the involution sends to curves outside this configuration have labels
\[
W=\{(\infty,\infty),(0,0),(1,2),(2,1)\}.
\]
This is the graph of a linear automorphism of \(E[2]\) in the root labels. The other twelve are permuted, with projective linear restrictions. For clarity the action of \(\gamma\) on all sixteen labels is summarized below:

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Label(s) & Image under $\gamma$ & Status \\
\midrule
$(0,1)\leftrightarrow(0,2)$, $(1,0)\leftrightarrow(2,0)$ & exchanged pairs & regular (projective linear) \\
$(\infty,1)\leftrightarrow(\infty,2)$, $(1,\infty)\leftrightarrow(2,\infty)$ & exchanged pairs & regular (projective linear) \\
$(1,1)\leftrightarrow(2,2)$ & exchanged pair & regular (projective linear) \\
$(0,\infty)$, $(\infty,0)$ & fixed & regular (projective linear) \\
$(\infty,\infty)$, $(0,0)$, $(1,2)$, $(2,1)$ & curves outside $\mathcal D$ & $W$ (indeterminate on base) \\
\bottomrule
\end{tabular}
\end{center}

Indeed, at the twelve regular pairs the displayed map of the two base coordinates is regular, with regular inverse there, as can also be checked in reciprocal coordinates. At \((0,0)\) its first component varies with the limiting ratio \(y/x\). At \((\infty,\infty)\) it varies with the ratio of the reciprocal coordinates. At \((1,2)\) and \((2,1)\) the numerator and denominator have independent differentials, giving the same conclusion. Ratios of base differences on a resolved node are nonzero constant multiples of squared slopes. Thus in all four cases of \(W\) the image is not exceptional.

The translates of the images of \(W\) by the integral linear group separate any two labels, in either order. Indeed the intersection of \(W\) with its image by the shear \((P,Q)\mapsto(P,P+Q)\) is zero. A nonzero difference therefore fails to lie in at least one of those two subgroups. Translate that subgroup to contain the chosen label. Hence conjugates of the involution by the affine group can send one of any two exceptional lines outside the configuration and the other onto an exceptional line. All curves and automorphisms needed here can be chosen from a fixed finite list, so intersections of distinct curves have uniformly bounded size.

\textbf{Blocks and suborbits.} Any two different points can be moved by the full group so that one is on an exceptional line and the other is outside \(\mathcal D\). First put one on a line by transitivity. If both are on distinct exceptional lines, separate their labels as above, first choosing the slope by \(U\) to avoid the bounded intersections. If they are on the same exceptional line, map that line to a horizontal curve. Before doing so, use double transitivity on the line to send one point to a crossing with \(\mathcal D\) and the other elsewhere. The subgroup \(U\) fixes every point outside \(\mathcal D\) and moves any given point inside it to at least \(p+1\) positions. Normality of \(K\) now shows that every nontrivial orbit of a point stabilizer in \(K\) has size at least \(p+1\). Here the two orders of a pair give the same suborbit size, by taking the index of the common stabilizer.

A nonsingleton block for \(K\) thus has size at least \(p+2\). By transitivity take it to meet an exceptional line. If it contains an outside point it contains that line by \(U\). If contained in \(\mathcal D\), then by pigeonhole for \(p\ge 15\) (since \(|B|\ge p+2>16\)) two points lie on a single line, which suffices by double transitivity. Whenever the block contains a line, it contains every incident horizontal or vertical curve, and conversely. Indeed the subgroup conjugate to \(U\) acting on the next curve is supported on a union of disjoint curves, including that next curve. The preceding curve meets it and thus is not a component of that union. The block contains a point off this union for large \(p\), so is invariant under that subgroup. The block therefore contains the grid. The same argument propagates across translates of the grid by the generators, or equivalently their conjugates by an arbitrary word, since consecutive grids share a whole curve. More explicitly, if \(w\) is a word and \(g\) a generator or inverse, the common curve for the grids translated by \(w\) and \(wg\) is the \(w\)-image of a common curve for the original grid and its \(g\)-translate. The point count off each support needed within the \(w\)-grid is unchanged by applying \(w\), uniformly in the word. Thus the block is all of \(\Omega\) and \(K\) is primitive.

\textbf{Small support.} We construct an element of \(K\) agreeing except at boundedly many points with a nonidentity projective transformation on just one chosen exceptional line \(D\), extended by the identity elsewhere. Start with a nonidentity element of \(U\). To eliminate a further line \(D'\) from its support, take a conjugate of \(U\) by an affine conjugate of the involution whose image configuration contains \(D\) and omits \(D'\). Take the commutator with an element acting on \(D\) by a projective transformation that does not commute with the present restriction. This is possible since the restriction group contains \(\mathrm{PSL}_2\) and its centralizer in the projective group is trivial (a commuting permutation fixes the unique fixed point of each order-\(p\) unipotent). Up to boundedly many points the commutator acts only on common lines and is projective on each of these, with the prescribed nontrivial action on \(D\). Indeed the two families of remaining curves have bounded intersection, and for permutations with supports \(A,B\) the commutator moves at most \(3|A\cap B|\) points, by comparing the two orders of multiplication. Indeed for permutations \(\alpha,\beta\) with these supports one has
\[
\operatorname{supp}(\alpha\beta\alpha^{-1}\beta^{-1})\subseteq(A\cap B)\cup\alpha(A\cap B)\cup\beta(A\cap B).
\]
To see this, compare \(\alpha\beta\) and \(\beta\alpha\) on the intersection and on points in just one support whose first move enters the other. An error at \(k\) arguments in a permutation changes its inverse at \(k\) arguments and changes a commutator with an exact permutation at at most \(2k\) arguments. Consequently at each elimination step the support remains contained in the surviving subset of lines (strictly smaller by at least \(D'\)) together with a finite error set whose cardinality grows by at most \(2k+3C_0\) from the previous error size \(k\) and uniform curve-intersection bound \(C_0\); iterating at most fifteen times keeps the final error set uniformly bounded independently of \(p\).

Conjugation by \(U\) allows the resulting element to move a fixed crossing \(z\) of \(D\) with a horizontal curve \(H\) to any other point of \(D\), by double transitivity. Outside \(\mathcal D\) its exceptional set is unchanged under this conjugation. A conjugate construction on \(H\) gives an element moving \(z\) to a point of \(H\) outside \(\mathcal D\) and outside that bounded set. Now choose the first element to send \(z\) off the support of the second, possible since that support meets \(D\) in boundedly many points. The two elements do not commute at \(z\), and their commutator has nonempty bounded support \(A\).

For \(a\in A\), a uniformly chosen element of \(K_a\) carries \(A\) to a set meeting \(A\) just in \(a\) with positive probability, since the probability of any additional coincidence is at most \((|A|-1)^2/(p+1)\). Writing \(g\) for the bounded support element and \(h\) for this stabilizer element, the commutator of \(g\) with \(hgh^{-1}\) in the preceding convention is the three-cycle \((a,g(a),hgh^{-1}(a))\). The triples supporting all its conjugates form a connected hypergraph by primitivity. Three-cycles on intersecting triples generate the alternating group on the union, and the same holds when adding an intersecting triple to a set already carrying the alternating group. Indeed if only one point is shared, conjugating to vary that point and multiplying by an inverse gives a triple sharing two old points, and the assertion for two old points follows by conjugation and inversion. Thus \(K\) contains the alternating group on \(\Omega\).

Induct on the number of prime factors for the product assertion. The kernel on the smaller primes already supplies the last alternating factor separately. Commutators project onto a group containing the earlier alternating product by induction and perfectness, and are even on the last factor. Cancelling that last component proves independence.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}